\documentclass[11pt,reqno]{amsart}
\usepackage{fullpage}
\usepackage{mathrsfs,graphicx,amsmath,amssymb,mathtools,fourier}
\usepackage[english]{babel}
\usepackage[url=false,isbn=false,related=false,
maxbibnames=5,minbibnames=3,style=numeric,sorting=nyt,backref=false]{biblatex}
\usepackage[autostyle]{csquotes}
\usepackage[breaklinks,pdfstartview=FitH]{hyperref}
\usepackage{aliascnt}
\hypersetup{colorlinks=true,citecolor=black,linkcolor=black,urlcolor=black}
\addto\extrasenglish{%
}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\leq}{\leqslant}
\renewcommand{\geq}{\geqslant}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\diff}{\mathop{}\!\mathrm{d}}

\DeclareMathOperator{\Rad}{Rad}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}
\newtheorem{definition}[definition]{Definition}
\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}

\numberwithin{equation}{section}
\let\originaltocsection\tocsection
\renewcommand{\tocsection}[3]{\originaltocsection{}{#2}{#3}}

\title{Improved scaling in the metric cotype inequality}

\author{Manor Mendel}
\address{(M.~M.) Mathematics and CS Department\\ The Open University of Israel\\ 1 University Road\\ Raanana 43107, Israel}
\email{manorme@openu.ac.il}

\date{\today}

\begin{document}
\begin{abstract}
Let \(2\le q<\infty\).
It is proved that every Banach space with Rademacher
cotype \(q\) satisfies the metric cotype \(q\) inequality with scaling
parameter \(m=O(n^{1/2+1/q})\).
The improved bound on the scaling is achieved by reducing the metric
cotype problem to a smoothing and approximation criterion on the
continuous torus. For a single unconditional kernel, the criterion
is controlled by its mean \(\ell_\infty\) radius and its variation
in the main diagonal direction.
The construction fits the universal smoothing and approximation scheme of Giladi, Mendel, and Naor.
The proofs were generated by GPT~6 Astra with the help of the author.
\end{abstract}
\maketitle
\enlargethispage{3pt}
\tableofcontents

\section{Introduction}

\subsection{Metric cotype and its scaling parameter}
A Banach space \(X\) has \emph{Rademacher cotype \(q\)}, where
\(2\le q<\infty\), if there is \(C<\infty\) such that, for every \(n\in\N\)
and \(v_1,\ldots,v_n\in X\),
\begin{equation}\label{eq:cotype}
 \biggl(\sum_{j=1}^n\bigl\|v_j\bigr\|^q\biggr)^{1/q}
 \le C\biggl(\E_{\varepsilon}
       \biggl\|\sum_{j=1}^n\varepsilon_jv_j\biggr\|^q\biggr)^{1/q}.
\end{equation}
Here and below, \(\varepsilon\) is uniform on \(\{-1,1\}^n\).
See the references in~\cite[§~1]{MN08} for background on this important linear property.

The metric cotype inequality replaces the vectors in \eqref{eq:cotype}
by long coordinate increments of a map on a discrete torus. Write
\(\Z_m=\Z/m\Z\), and let \(e_1,\ldots,e_n\) be the coordinate vectors.

\begin{definition}[Metric cotype~\cite{MN08}]\label{def:metric-cotype}
Let \((M,d)\) be a metric space and \(q>0\). We say that \(M\) has
\emph{metric cotype \(q\)} if there is a constant \(\Gamma>0\) such
that, for every \(n\in\N\), there is an even positive integer \(m\)
for which every map \(f:\Z_m^n\to M\) satisfies the
\emph{metric cotype inequality}
\begin{equation}\label{eq:metric-cotype}
 \sum_{j=1}^n\E_x
 d\Bigl(f\Bigl(x+\tfrac m2e_j\Bigr),f(x)\Bigr)^q
 \le\Gamma^q m^q
 \E_{x,\varepsilon}d\bigl(f(x+\varepsilon),f(x)\bigr)^q.
\end{equation}
Here \(x\) and \(\varepsilon\) are independent and uniform on
\(\Z_m^n\) and \(\{-1,1\}^n\), respectively.%
\footnote{The original definition of metric cotype in~\cite{MN08} averages $\varepsilon$
over $\{-1,0,1\}^n$. The two definitions are equivalent up-to the metric cotype constant~\cite[§~4]{EMN19}.}
\end{definition}

For maps \(f:\Z_m^n\to X\) into a Banach space and \(q\ge2\), we use
the notation
\begin{align}
 \mathcal L(f)
 &=\biggl(\sum_{j=1}^n\E_x
       \Bigl\|f\Bigl(x+\tfrac m2e_j\Bigr)-f(x)\Bigr\|^q\biggr)^{1/q},
        &
 \mathcal E(f)
 &=\bigl(\E_{x,\varepsilon}\bigl\|f(x+\varepsilon)-f(x)\bigr\|^q\bigr)^{1/q}.
       \label{eq:long-sign}
\end{align}
Thus \eqref{eq:metric-cotype} reads
\(\mathcal L(f)\le\Gamma m\,\mathcal E(f)\).

It was proved in \cite{MN08} that metric cotype \(q\)
and Rademacher cotype \(q\) coincide for Banach spaces, with comparable
constants. This qualitative equivalence guarantees an admissible
\(m\) for every \(n\).
The parameter $m$ is called the \emph{scaling parameter} of the metric cotype inequality.
Obtaining a small \(m\) is a separate quantitative problem which is the subject of this paper.

The scaling parameter is important for applications as it determines
the sizes of finite \(\ell_\infty\) grids to which the inequality
can be applied, and hence the resulting distortion bounds
\cite[\S~7]{MN08}.
A two-point test \cite[Lemma 2.3]{MN08} shows that a non-singleton
metric space with metric cotype constant \(\Gamma\) requires
\(m\gtrsim_\Gamma n^{1/q}\). We therefore say that it has
\emph{sharp metric cotype \(q\)} if there are constants
\(A,\Gamma<\infty\), independent of \(n\), such that for every \(n\)
one can choose an even \(m\le A n^{1/q}\) for which
\eqref{eq:metric-cotype} holds for every \(f\).
Sharp scaling yields obstructions
to coarse and uniform embeddings: if a metric space has sharp
metric cotype \(q\), with \(q\ge2\), then \(\ell_p\) admits no coarse
or uniform embedding into it for any \(p>q\)
\cite{MN08}.
The \emph{sharp metric cotype conjecture} asks whether every Banach
space of Rademacher cotype \(q\), for \(2\le q<\infty\), has sharp
metric cotype \(q\) \cite[\S~8]{MN08}.

For general Banach spaces of Rademacher cotype \(q\), the original proof in~\cite{MN08} gave metric cotype $q$ with \(m=O(n^{2+1/q})\).
It was later improved to
\(m=O(n^{1+1/q})\)~\cite{GMN11}. Here we further improve the bound on the scaling parameter.

\begin{theorem}\label{thm:main}
Let \(2\le q<\infty\), and suppose that \(X\) satisfies \eqref{eq:cotype}
with constant \(C\). For every \(n\in\N\), there is a positive integer
\(m\), divisible by four, with
\begin{math} 
 m\le16n^{1/2+1/q},
\end{math}
such that
\begin{math}
 \mathcal L(f)\le (1+C)m\,\mathcal E(f)
\end{math}
for every \(f:\Z_m^n\to X\).
\end{theorem}

\subsection{Further results and the relation to previous work}

A universal smoothing and approximation scheme for metric cotype in
Banach spaces was isolated in~\cite{GMN11} (already implicit in~\cite{MN08}):
convolution operators approximate the original map while
controlling randomized sums of their coordinate differences. Their
construction has approximation constant \(A=O(n)\) and bounded
smoothing constant \(S\). They also proved the obstruction
\(AS\gtrsim_q\sqrt n\), under a lower bound on \(m/A\).
The present paper gives a matching upper bound: our construction has
\(A=O(\sqrt n)\) and \(S=4\), so \(AS=O(\sqrt n)\).
Thus it attains the optimal order for the universal scheme, as
discussed in \autoref{sec:gmn}.

The sharp metric cotype conjecture remains unresolved for general Banach
spaces of Rademacher cotype \(q\). It is known for
K-convex spaces~\cite{MN08}, and
for \(L_1\)~\cite{CWX26}  and the Schatten trace class~\cite{JLW26}.
In \autoref{app:k-convex} we give two continuous-torus proofs of
the K-convex case, using the Rademacher projection directly
and type--cotype duality.

Beyond Banach spaces, metric cotype has been studied for other classes of
metric spaces; see~\cite{VW10,EMN19,ANN18,CSZ26}.
For a wider perspective on the relevance of the metric cotype inequality to metric geometry, see~\cite{MN08,EMN19}.

\subsection{Outline of the proof of \autoref{thm:main}}\label{sec:outline}

The proof of \autoref{thm:main} follows the smoothing and approximation strategy of~\cite{MN08,GMN11}: average the map, apply
Rademacher cotype to coordinate differences of the averages, and
telescope to obtain long increments. The quantitative task is to
keep both the approximation error and the Rademacher differences small in comparison to $\mathcal E(f)$.

We implement this strategy on the continuous torus
\(\mathbb T=(\R/(m/2)\Z)^n\). Extend each parity class $\eta\in\{0,1\}^n$ of \(f\) to
the step function \(F_\eta(u)=f(2\lfloor u\rfloor+\eta)\) for $u\in\mathbb T$.
Set
\(G_\eta=F_\eta*K\), where \(K\) is an unconditional probability
density. Write
\[
 M(K)=\int_{\R^n}\bigl\|z\bigr\|_\infty K(z)\diff z,
 \qquad D(K)=\biggl\|\sum_{j=1}^n\partial_jK\biggr\|_{L_1(\R^n)}.
\]
In \autoref{prop:estimates} we will prove the following estimates:
\begin{align*}
 \bigl(\E_{\eta,u}\bigl\|F_\eta(u)-G_\eta(u)\bigr\|^q\bigr)^{1/q}
 &\le2(1+M(K))\mathcal E(f),
 &\biggl(\E_{\eta,u,\varepsilon}
   \biggl\|\sum_{j=1}^n\varepsilon_j\partial_jG_\eta(u)\biggr\|^q
       \biggr)^{1/q}
 &\le(2+D(K))\mathcal E(f).
\end{align*}
Here \(\eta,u,\varepsilon\) are independent, with \(\eta\) uniform on
\(\{0,1\}^n\), $\varepsilon$ uniform on $\{-1,1\}^n$ and \(u\) Haar-uniform on \(\mathbb T\).
Apply Rademacher cotype to the sequence of vectors
\(\partial_1G_\eta(u),\ldots,\partial_nG_\eta(u)\), for every $u\in\mathbb T$.
Then, integrate $\partial_j G_\eta$ along
coordinate segments of length \(m/4\), and add the two endpoint
errors. This yields
\begin{equation*}
 \mathcal L(f)\lesssim
 \bigl((1+M(K))n^{1/q}+Cm(1+D(K))\bigr)\,\mathcal E(f).
\end{equation*}

The key new observation is the directional smoothing estimate above.
We slice the kernel along diagonal lines and use the one-dimensional
cancellation estimate (\autoref{lem:cancellation}).
Unconditionality gives the same
variation \(D(K)\) in every sign direction.

For the product kernel
\[
 K_r(z)=r^{-n}\prod_{j=1}^n\rho\bigl(z_j/r\bigr),
 \qquad \rho(t)=\tfrac32\bigl(1-|t|\bigr)_+^2,
\]
the support gives \(M(K_r)\le r\), while independence and centering of
the logarithmic derivatives evaluated at independent samples give
\(D(K_r)\le\sqrt{12n}/r\).
Taking \(r=2\sqrt n\) therefore gives approximation error
\(O(\sqrt n)\mathcal E(f)\) and a bounded smoothing constant.
This convolution construction supplies
the improvement within the strategy of \cite{MN08,GMN11}.

\subsection{AI statement}

The proofs in this paper were obtained by GPT~6 Astra.
Most of the writing was done by GPT~6 Astra and GPT~6.1 Sol.
The author's contributions consist of posing the questions;
guiding the AI toward improved bounds, simpler arguments, and clearer exposition; manually editing the text at some points,
and verifying the correctness of the proofs.
The author does not claim credit for the result.
This paper is intended to be posted online and will not be submitted to a mathematical journal.

\section{Preliminaries}

From now on, all Banach spaces are real. This is without loss of
generality: a complex Banach space and its underlying real space
have the same norm, Rademacher sums, and metric, so their Rademacher
type and cotype, K-convexity, and metric cotype constants coincide.

All finite averages and all Haar measures on tori are normalized.
Coordinate sums, such as the sum in \eqref{eq:long-sign}, are not normalized.
Convolution of a periodic function with a kernel on \(\R^n\) means
\[
 (h*K)(u)=\int_{\R^n}h(u-z)K(z)\diff z.
\]

For \(v,z\in\R^n\), write \(v\odot z=(v_1z_1,\ldots,v_nz_n)\).
A function \(h:\R^n\to\R\) is \emph{unconditional} if it is invariant
under coordinate sign changes, i.e., $h(\varepsilon\odot v)=h(v)$ for every $v\in\R^n$ and $\varepsilon\in\{-1,1\}^n$.


Fix \(n\), an integer \(m\) divisible by four, and \(f:\Z_m^n\to X\).
For \(S\subseteq\{1,\ldots,n\}\), let
\(\varepsilon_S=\sum_{j\in S}\varepsilon_je_j\).

\begin{lemma}\label{lem:increments}
For every fixed \(S\subseteq\{1,\ldots,n\}\),
\begin{equation}\label{eq:masked}
 \bigl(\E_{x,\varepsilon}
       \bigl\|f\bigl(x+2\varepsilon_S\bigr)-f(x)\bigr\|^q\bigr)^{1/q}\le2\mathcal E(f).
\end{equation}
Let \(Y=(Y_1,\ldots,Y_n)\) be a random vector taking values in \(\Z^n\).
Assume that its law is uncondtional.
If \(\|Y\|_\infty\le L\) almost surely, where \(L\) is a nonnegative integer,
then, for a uniform \(x\in\Z_m^n\) independent of \(Y\),
\begin{equation}\label{eq:integer-shift}
 \bigl(\E_{x,Y}\bigl\|f(x+2Y)-f(x)\bigr\|^q\bigr)^{1/q}\le2L\mathcal E(f).
\end{equation}
\end{lemma}

\begin{proof}
Let \(\varepsilon'_j=\varepsilon_j\) for \(j\in S\) and
\(\varepsilon'_j=-\varepsilon_j\) otherwise. Both \(\varepsilon\) and
\(\varepsilon'\) are uniform sign vectors, and
\(\varepsilon+\varepsilon'=2\varepsilon_S\). Split the increment into
these two steps and apply Minkowski's inequality. Translation invariance
of \(x\) gives \(\mathcal E(f)\) for the norm of each step, proving \eqref{eq:masked}.
The two sign vectors need not be independent.

For \eqref{eq:integer-shift}, condition on all the magnitudes \(|Y_j|\).
The signs of the nonzero coordinates are independent uniform signs;
we can supply additional independent signs in the zero coordinates.
Thus, conditionally, \(Y\) has the form
\[
 Y=\sum_{\ell=1}^L\varepsilon_{S_\ell},
 \qquad S_\ell=\bigl\{j:\bigl|Y_j\bigr|\ge\ell\bigr\}.
\]
Keep the magnitudes fixed and telescope along the partial sums
\(2\sum_{k=1}^{\ell}\varepsilon_{S_k}\).
For each fixed \(\varepsilon\), translating the uniform \(x\) removes
the preceding partial sum from each term. Thus Minkowski's inequality
and \eqref{eq:masked} give
\begin{align*}
 \bigl(\E_{x,\varepsilon}\bigl\|f(x+2Y)-f(x)\bigr\|^q\bigr)^{1/q}
 \le\sum_{\ell=1}^L
   \bigl(\E_{x,\varepsilon}
     \bigl\|f\bigl(x+2\varepsilon_{S_\ell}\bigr)-f(x)\bigr\|^q\bigr)^{1/q}
 \le2L\mathcal E(f).
\end{align*}
Average the \(q\)-th power of this bound over the magnitudes to
obtain \eqref{eq:integer-shift}.
\end{proof}

Let \(\mathbb T=(\R/(m/2)\Z)^n\) be the $n$-dimensional continuous torus of girth $m/2$.
For each parity vector
\(\eta\in\{0,1\}^n\), define \(F_\eta:\mathbb T\to X\) by
\begin{equation}\label{eq:extension}
 F_\eta(u)=f(2\lfloor u\rfloor+\eta),\qquad u\in\mathbb T,
\end{equation}
where the floor is taken coordinatewise and the argument of \(f\) is
reduced modulo \(m\).
Throughout the proof, \(\eta\), \(u\), and \(\varepsilon\) are independent
and uniform on \(\{0,1\}^n\), \(\mathbb T\), and \(\{-1,1\}^n\),
respectively. Thus, for a family of functions \(h_\eta:\mathbb T\to X\),
\[
 \E_{\eta,u}\bigl\|h_\eta(u)\bigr\|^q
 =\frac{1}{2^n\bigl(m/2\bigr)^n}\sum_{\eta\in\{0,1\}^n}
   \int_{[0,m/2)^n}\bigl\|h_\eta(u)\bigr\|^q\diff u.
\]
An additional subscript \(\varepsilon\) means that we also average over
the \(2^n\) sign vectors. We keep these averages explicit: \(u\in \mathbb T\) records
the position, \(\eta\in\{0,1\}^n\) the parity class, and \(\varepsilon\in\{-1,1\}^n\) the direction
in the Rademacher average.

\begin{lemma}\label{lem:real-increments}
For every \(v\in\R^n\),
\begin{equation}\label{eq:real-increments}
 \bigl(\E_{\eta,u,\varepsilon}
   \bigl\|F_\eta(u+\varepsilon\odot v)-F_\eta(u)\bigr\|^q\bigr)^{1/q}
 \le2\bigl\lceil\bigl\|v\bigr\|_\infty\bigr\rceil\mathcal E(f).
\end{equation}
\end{lemma}

\begin{proof}
Write \(u=y+t\), where \(y,t\) are independent and uniform on
\(\{0,\ldots,m/2-1\}^n\) and \([0,1)^n\), respectively, and independent
of \(\eta,\varepsilon\). Then
\[
 F_\eta(u+\varepsilon\odot v)-F_\eta(u)=f(x+2Y)-f(x),
 \qquad x=2y+\eta,\quad Y=\lfloor t+\varepsilon\odot v\rfloor.
\]
Here \(x\) is uniform on \(\Z_m^n\) and independent of \(Y\).
The coordinates of \(Y\) are independent, with
\(|Y_j|\le\lceil\|v\|_\infty\rceil\). Replacing
\((t_j,\varepsilon_j)\) by \((1-t_j,-\varepsilon_j)\) changes \(Y_j\)
to \(-Y_j\) almost surely, so each coordinate is symmetric.
Apply \eqref{eq:integer-shift}.
\end{proof}

\section{General convolution kernels}\label{sec:kernels}

Let \(K=K_n\) be
an unconditional probability density such that
\begin{equation}\label{eq:kernel-assumptions}
 K\in W^{1,1}\bigl(\R^n\bigr),\qquad
 M(K)=\int_{\R^n}\bigl\|z\bigr\|_\infty K(z)\diff z<\infty.
\end{equation}
Here \(W^{1,1}\) means that the function and all its first weak
partial derivatives are integrable. We write
\begin{equation}\label{eq:directional-variation}
 D(K)=\bigl\|\partial_{\mathbf1}K\bigr\|_{L_1(\R^n)},
 \qquad \partial_{\mathbf1}K=\sum_{j=1}^n\partial_jK.
\end{equation}

The following
bound on the scaling parameter in terms of \(M(K)\) and \(D(K)\) is main result of the section.

\begin{theorem}\label{thm:kernel-criterion}
Suppose that \(X\) satisfies \eqref{eq:cotype} with constant \(C\),
and that \(K\) is an unconditional probability density satisfying~\eqref{eq:kernel-assumptions}. For every
positive integer \(m\) divisible by four and every
\(f:\Z_m^n\to X\),
\begin{equation}\label{eq:all-scales}
 \mathcal L(f)\le
 \Bigl(4(1+M(K))n^{1/q}+\frac{Cm}{4}(2+D(K))\Bigr)\mathcal E(f).
\end{equation}
In particular, there is an admissible scale
\begin{equation}\label{eq:general-scale}
 m=4\Bigl\lceil
       \Bigl(1+\frac{M(K)D(K)}2\Bigr)n^{1/q}
       \Bigr\rceil
\end{equation}
for which \(\mathcal L(f)\le(1+C)m\mathcal E(f)\) for every \(f\).
\end{theorem}

Before proving \autoref{thm:main},
we first state a more general continuous smoothing and approximation criterion.
Here, the kernels may vary with the coordinate.

\begin{proposition}\label{prop:smoothing-criterion}
Let \(2\le q<\infty\), let \(n\in\N\), and let \(m\) be a positive
integer divisible by four. Suppose that \(X\) satisfies
\eqref{eq:cotype} with constant \(C\). Let \(K_1,\ldots,K_n\) be
probability densities on \(\R^n\) such that the weak derivative
\(\partial_jK_j\) belongs to \(L_1(\R^n)\) for each \(j\).
For \(f:\Z_m^n\to X\), put \(G_{\eta,j}=F_\eta*K_j\).
Suppose that \(A,S\ge0\) satisfy
\begin{align}
 \biggl(\frac1n\sum_{j=1}^n\E_{\eta,u}
       \bigl\|F_\eta(u)-G_{\eta,j}(u)\bigr\|^q\biggr)^{1/q}
 &\le A\mathcal E(f),\label{eq:continuous-approximation}\\
 \biggl(\E_{\eta,u,\varepsilon}
       \biggl\|\sum_{j=1}^n\varepsilon_j
                    \partial_jG_{\eta,j}(u)\biggr\|^q\biggr)^{1/q}
 &\le S\mathcal E(f)\label{eq:continuous-smoothing}
\end{align}
for every \(f:\Z_m^n\to X\). Then every such \(f\) satisfies
\begin{equation}\label{eq:continuous-criterion}
 \mathcal L(f)\le
 \Bigl(2An^{1/q}+\frac{CmS}{4}\Bigr)\mathcal E(f).
\end{equation}
\end{proposition}

\begin{proof}
Since \(F_\eta\) is bounded, convergence of the difference quotients
of \(K_j\) in \(L_1\) gives
\(\partial_jG_{\eta,j}=F_\eta*\partial_jK_j\).
This derivative is continuous by continuity of translations in
\(L_1\). Apply \eqref{eq:cotype}  and
\eqref{eq:continuous-smoothing},
\begin{equation} \label{eq:G-eneragy-bound}
 \biggl(\sum_{j=1}^n\E_{\eta,u}
       \bigl\|\partial_jG_{\eta,j}(u)\bigr\|^q\biggr)^{1/q}
\le C \biggl(\E_{\eta,u,\varepsilon}
      \biggl\|\sum_{j=1}^n\varepsilon_j
                   \partial_jG_{\eta,j}(u)\biggr\|^q\biggr)^{1/q}
                    \le CS\mathcal E(f).
\end{equation}
Since \(m/4\) is an integer, the definition of \(F_\eta\) gives
\[
 \mathcal L(f)=
 \biggl(\sum_{j=1}^n\E_{\eta,u}
   \Bigl\|F_\eta\Bigl(u+\tfrac m4e_j\Bigr)-F_\eta(u)\Bigr\|^q
       \biggr)^{1/q}.
\]
Replace \(F_\eta\) by \(G_{\eta,j}\) at both endpoints in the
\(j\)-th summand. Minkowski's inequality and translation invariance
of Haar measure give
\begin{equation}\label{eq:replace-F-w-G}
 \mathcal L(f)\le
  \biggl(\sum_{j=1}^n\E_{\eta,u}
    \Bigl\|G_{\eta,j}\Bigl(u+\tfrac m4e_j\Bigr)-G_{\eta,j}(u)\Bigr\|^q
        \biggr)^{1/q}
  +2\biggl(\sum_{j=1}^n\E_{\eta,u}
      \bigl\|F_\eta(u)-G_{\eta,j}(u)\bigr\|^q\biggr)^{1/q}.
\end{equation}
The last term is at most \(2An^{1/q}\mathcal E(f)\) by
\eqref{eq:continuous-approximation}. For the first term, the
fundamental theorem of calculus, Minkowski's inequality, and
translation invariance in each summand yield
\begin{multline}\label{eq:G-bound}
 \biggl(\sum_{j=1}^n\E_{\eta,u}
  \Bigl\|G_{\eta,j}\Bigl(u+\tfrac m4e_j\Bigr)-G_{\eta,j}(u)\Bigr\|^q
       \biggr)^{1/q}
 \le\int_0^{m/4}
    \biggl(\sum_{j=1}^n\E_{\eta,u}
      \bigl\|\partial_jG_{\eta,j}\bigl(u+te_j\bigr)\bigr\|^q\biggr)^{1/q}\diff t\\
 =\frac m4\biggl(\sum_{j=1}^n\E_{\eta,u}
      \bigl\|\partial_jG_{\eta,j}(u)\bigr\|^q\biggr)^{1/q}
 \le\frac{CmS}{4}\mathcal E(f),
\end{multline}
where the last inequality follows from~\eqref{eq:G-eneragy-bound}.
Combining these estimates proves \eqref{eq:continuous-criterion}.
\end{proof}

We next specialize to a single unconditional kernel and prove \autoref{thm:main}.

\begin{lemma}\label{lem:cancellation}
Let \(X\) be a Banach space, let \(\phi\ge0\) belong to
\(W^{1,1}(\R)\), and let \(h:\R\to X\) be bounded and strongly
measurable. If
\[
 \bigl\|h(t)-h(s)\bigr\|_X\le A(|t-s|+1)\qquad(s,t\in\R),
\]
then
\begin{equation}\label{eq:cancellation}
 \bigl\|\int_{\R}\phi'(t)h(t)\diff t\bigr\|_X
 \le A\Bigl(\int_{\R}\phi(t)\diff t
              +\frac12\int_{\R}\bigl|\phi'(t)\bigr|\diff t\Bigr).
\end{equation}
\end{lemma}

\begin{proof}
First suppose that \(\phi\) is nonnegative, compactly supported,
and piecewise linear with finitely many pieces. For \(s>0\), write
its superlevel set, consisting of the points where \(\phi\) exceeds
\(s\), as a finite union of disjoint open intervals:
\[
 \{t\in\R:\phi(t)>s\}=\bigcup_k\bigl(a_k(s),b_k(s)\bigr).
\]
To change variables from \(t\) to \(s=\phi(t)\), first consider one
nonconstant linear piece \((a,b)\). For \(s\) strictly between
\(\phi(a)\) and \(\phi(b)\), let \(t(s)\) be the unique point of
this piece with \(\phi(t(s))=s\). Since \(\diff s=\phi'(t)\diff t\),
\[
 \int_a^b\phi'(t)h(t)\diff t
 =\begin{cases}
   \displaystyle\int_{\phi(a)}^{\phi(b)}h(t(s))\diff s,
       &\phi(a)<\phi(b),\\[6pt]
   \displaystyle-\int_{\phi(b)}^{\phi(a)}h(t(s))\diff s,
       &\phi(a)>\phi(b).
 \end{cases}
\]
Thus an increasing piece contributes with a plus sign and a
decreasing piece with a minus sign; constant pieces contribute zero.
Except at the finitely many levels attained at breakpoints, each
\(a_k(s)\) lies on an increasing piece and each \(b_k(s)\) lies on
a decreasing piece. These are all the points where \(\phi(t)=s\).
Summing the contributions of the linear pieces therefore gives
\begin{equation}\label{eq:level-cancellation}
 \int_{\R}\phi'(t)h(t)\diff t
 =\int_0^\infty\sum_k
       \bigl(h\bigl(a_k(s)\bigr)-h\bigl(b_k(s)\bigr)\bigr)\diff s.
\end{equation}
The layer-cake identity and the same change of variables give
\[
 \int_0^\infty\sum_k\bigl(b_k(s)-a_k(s)\bigr)\diff s=\int_{\R}\phi,
 \qquad
 \int_0^\infty\sum_k1\diff s=\frac12\int_{\R}\bigl|\phi'\bigr|.
\]
The triangle inequality now proves \eqref{eq:cancellation}.

Every nonnegative \(\phi\in W^{1,1}(\R)\) is a limit in
\(W^{1,1}\) of nonnegative compactly supported piecewise linear
functions: multiply by nonnegative compactly supported cutoffs, smooth
by a nonnegative mollifier, and interpolate on a fine partition.
Since \(h\) is bounded, \(L_1\) convergence of the derivatives allows
passage to the limit on the left-hand side of \eqref{eq:cancellation}.
Convergence in \(W^{1,1}\) allows passage to the limit in both terms
on the right-hand side as well.
\end{proof}

For a differentiable function \(h:\mathbb T\to X\), write
\(
 \partial_\varepsilon h(u)=\sum_{j=1}^n\varepsilon_j\partial_jh(u).
\)
Derivatives are taken in \(u\), with \(\varepsilon\) held fixed.
We use the same notation for functions on \(\R^n\).

\begin{proposition}\label{prop:estimates}
Let \(K\) be an unconditional probability density satisfying
\eqref{eq:kernel-assumptions}, and put
\(G_\eta=F_\eta*K\). Then \(G_\eta\) is continuously differentiable,
and
\begin{align}
 \bigl(\E_{\eta,u}\bigl\|F_\eta(u)-G_\eta(u)\bigr\|^q\bigr)^{1/q}
 &\le2(1+M(K))\mathcal E(f),\label{eq:approximation}\\
 \bigl(\E_{\eta,u,\varepsilon}
   \bigl\|\partial_\varepsilon G_\eta(u)\bigr\|^q\bigr)^{1/q}
 &\le(2+D(K))\mathcal E(f).\label{eq:gradient}
\end{align}
\end{proposition}

\begin{proof}
The regularity of \(G_\eta\) and the identity
\(\partial_jG_\eta=F_\eta*\partial_jK\) follow from the
difference-quotient argument in the proof of
\autoref{prop:smoothing-criterion}.

Let \(V\) have density \(K\). Unconditionality gives
\(G_\eta(u)=\E_{V,\varepsilon}F_\eta(u-\varepsilon\odot V)\).
Minkowski's inequality, followed by Jensen's inequality in
\(\varepsilon\) and \eqref{eq:real-increments}, yields
\begin{multline*}
 \bigl(\E_{\eta,u}\bigl\|F_\eta(u)-G_\eta(u)\bigr\|^q\bigr)^{1/q}
 \le\E_V\bigl(\E_{\eta,u,\varepsilon}
   \bigl\|F_\eta(u-\varepsilon\odot V)-F_\eta(u)\bigr\|^q\bigr)^{1/q}\\
 \le2\E\bigl\lceil\bigl\|V\bigr\|_\infty\bigr\rceil\mathcal E(f)
 \le2(1+M(K))\mathcal E(f).
\end{multline*}

For smoothing, identify \(\R^{n-1}\) with \(\{w\in\R^n:w_n=0\}\)
and put \(\phi_w(t)=K(w+t\mathbf1)\). The linear change of variables
\(z=w+t\mathbf1\) has Jacobian one. For almost every \(w\), the
section \(\phi_w\) is nonnegative and belongs to \(W^{1,1}(\R)\), with
\(\phi_w'(t)=\partial_{\mathbf1}K(w+t\mathbf1)\). Differentiating
\(K(\varepsilon\odot z)=K(z)\) in the weak sense gives
\((\partial_jK)(\varepsilon\odot z)=\varepsilon_j\partial_jK(z)\)
for almost every \(z\). Hence
\[
 \bigl(\partial_\varepsilon K\bigr)(\varepsilon\odot z)
 =\sum_{j=1}^n\varepsilon_j^2\partial_jK(z)
 =\partial_{\mathbf1}K(z).
\]
Changing variables first by the coordinate sign changes and then by
\(z=w+t\mathbf1\) therefore gives
\[
 \partial_\varepsilon G_\eta(u)
 =\int_{\R^{n-1}}\int_{\R}
      \phi_w'(t)F_\eta(u-\varepsilon\odot(w+t\mathbf1))
          \diff t\diff w.
\]
For fixed \(w\), regard
\[
 h_w(t)(\eta,u,\varepsilon)
     =F_\eta(u-\varepsilon\odot(w+t\mathbf1))
\]
as an \(L_q(\eta,u,\varepsilon;X)\)-valued function. It is bounded and
strongly measurable. For fixed \(s,t\in\R\), substitute
\(u'=u-\varepsilon\odot(w+s\mathbf1)\). Conditional on each sign vector,
\(u'\) remains Haar-uniform, and the difference becomes
\(F_\eta(u'-(t-s)\varepsilon)-F_\eta(u')\).
Thus \eqref{eq:real-increments} gives
\[
 \bigl\|h_w(t)-h_w(s)\bigr\|_{L_q(\eta,u,\varepsilon;X)}
 \le2\lceil|t-s|\rceil\mathcal E(f)
 \le2(|t-s|+1)\mathcal E(f).
\]
Apply \autoref{lem:cancellation} and then Minkowski's inequality in
\(w\). Since
\[
 \int_{\R^{n-1}}\int_{\R}\phi_w(t)\diff t\diff w=1,
 \qquad
 \int_{\R^{n-1}}\int_{\R}\bigl|\phi_w'(t)\bigr|\diff t\diff w=D(K),
\]
we obtain \eqref{eq:gradient}.
\end{proof}

\begin{proof}[Proof of~\autoref{thm:kernel-criterion}]
Apply \autoref{prop:smoothing-criterion} with \(K_j=K\) for every
\(j\). By \autoref{prop:estimates}, we may take
\(A=2(1+M(K))\) and \(S=2+D(K)\), which gives
\eqref{eq:all-scales}.

For \(r>0\), the dilation \(K_r(z)=r^{-n}K(z/r)\) satisfies
\begin{equation}\label{eq:dilation}
 M\bigl(K_r\bigr)=rM(K),\qquad D\bigl(K_r\bigr)=D(K)/r.
\end{equation}
Moreover, \(D(K)>0\) (otherwise almost every integrable line section
of \(K\) would be constant, hence zero).
Take \(r=D(K)/2\). Then \(D(K_r)=2\), and \eqref{eq:all-scales}
applied to \(K_r\) gives
\[
 \mathcal L(f)\le
 \Bigl(4\Bigl(1+\frac{M(K)D(K)}2\Bigr)n^{1/q}+Cm\Bigr)
       \mathcal E(f).
\]
By \eqref{eq:general-scale},
\(4(1+M(K)D(K)/2)n^{1/q}\le m\), so the last bound is at most
\((1+C)m\mathcal E(f)\).
\end{proof}

\section{A simple product kernel}\label{sec:product}

The following lemma gives a one-dimensional sufficient condition for \(M(K_n)D(K_n)=O(\sqrt n)\).
For an absolutely continuous density
\(\rho\), denote
\[
 I(\rho)=\int_{\{\rho>0\}}\frac{\rho'\bigl(t\bigr)^2}{\rho(t)}\diff t.
\]
$I(\rho)$ is called in statistics the Fisher information of the parametrized densities $p_\theta(x)=\rho(x-\theta)$.

\begin{lemma}\label{lem:product-kernel}
Let \(\rho\in W^{1,1}(\R)\) be an even probability density supported
on \([-a,a]\), and assume \(I(\rho)<\infty\). Then
\(K_n(z)=\prod_{j=1}^n\rho(z_j)\) satisfies
\begin{equation}\label{eq:product-bound}
 M\bigl(K_n\bigr)\le a,\qquad D\bigl(K_n\bigr)\le\sqrt{nI(\rho)}.
\end{equation}
In particular, every fixed such \(\rho\) satisfies
\begin{equation}\label{eq:criterion}
 M\bigl(K_n\bigr)D\bigl(K_n\bigr)=O(\sqrt n).
\end{equation}
\end{lemma}

\begin{proof}
Let \(T_1,\ldots,T_n\) be independent random variables with density \(\rho\), and put
\(S_j=\rho'(T_j)/\rho(T_j)\), defining the ratio to be zero where
\(\rho=0\). These values do not affect the law of \(S_j\), since
\(\Pr(\rho(T_j)=0)=0\). The weak product rule gives
\[
 \partial_jK_n(z)=\rho'\bigl(z_j\bigr)\prod_{k\ne j}\rho\bigl(z_k\bigr).
\]
Moreover, \(\rho'=0\) almost everywhere on \(\{\rho=0\}\), so summing
over \(j\) yields, for almost every \(z\in\R^n\),
\[
 \partial_{\mathbf1}K_n(z)
 =\sum_{j=1}^n\rho'\bigl(z_j\bigr)\prod_{k\ne j}\rho\bigl(z_k\bigr)
 =K_n(z)\sum_{j=1}^n\frac{\rho'\bigl(z_j\bigr)}{\rho\bigl(z_j\bigr)}.
\]
Since \((T_1,\ldots,T_n)\) has joint density \(K_n\), it follows that
\begin{equation}\label{eq:score-identity}
 D\bigl(K_n\bigr)=\int_{\R^n}\bigl|\partial_{\mathbf1}K_n(z)\bigr|\diff z\\
 =\int_{\R^n}
    \biggl|\sum_{j=1}^n\frac{\rho'\bigl(z_j\bigr)}{\rho\bigl(z_j\bigr)}\biggr|
    K_n(z)\diff z
 =\E\biggl|\sum_{j=1}^nS_j\biggr|.
\end{equation}
The integrable density \(\rho\in W^{1,1}(\R)\) tends to zero at both
ends of the line.
Consequently,
\[\E \bigl[S_j\bigr]= \int_{\R}\frac{\rho'(t)}{\rho(t)} \rho(t)dt=0, \quad\text{while} \quad
\E \bigl[S_j^2\bigr]=\int_{\R}\frac{\rho'\bigl(t\bigr)^2}{\rho\bigl(t\bigr)^2} \rho(t)dt=I(\rho).
\]
Hence independence and Cauchy--Schwarz imply
\[ D\bigl(K_n\bigr)^2=\biggl(\E\biggl|\sum_{j=1}^nS_j\biggr| \biggr)^2 \leq
\E\biggl[\biggl(\sum_{j=1}^nS_j\biggr)^2 \biggr]
=\E\biggl[\sum_{j=1}^nS_j^2 \biggr] =nI(\rho).\]
The support gives \(M(K_n)\le a\).
\end{proof}

We choose the squared-tent probability density
\begin{equation}\label{eq:kernel}
 \rho(t)=\frac32\bigl(1-|t|\bigr)_+^2,
 \qquad K_r(z)=r^{-n}\prod_{j=1}^n\rho\bigl(z_j/r\bigr).
\end{equation}
It is even, belongs to \(W^{1,1}(\R)\), and satisfies
\[
 \int_{\R}\rho(t)\diff t=3\int_0^1\bigl(1-t\bigr)^2\diff t=1,
 \qquad
 \rho'(t)=-3\operatorname{sgn}(t)(1-|t|)
       \quad(0<|t|<1).
\]
Consequently,
\begin{equation}\label{eq:squared-tent-information}
 \frac{\bigl|\rho'(t)\bigr|^2}{\rho(t)}=6\quad(0<|t|<1),
 \qquad I(\rho)=12.
\end{equation}
For \(r=2\sqrt n\), \autoref{lem:product-kernel} and
\eqref{eq:dilation} give
\begin{equation}\label{eq:chosen-kernel-bounds}
 M\bigl(K_r\bigr)\le2\sqrt n,\qquad D\bigl(K_r\bigr)\le\sqrt3<2.
\end{equation}
Although \(\rho\) is not differentiable at zero, \autoref{prop:estimates}
ensures that \(F_\eta*K_r\) is continuously differentiable.

\begin{proof}[Proof of \autoref{thm:main}]
By \eqref{eq:all-scales} and \eqref{eq:chosen-kernel-bounds},
\[
 \mathcal L(f)\le
 \bigl(4(1+2\sqrt n)n^{1/q}+Cm\bigr)\mathcal E(f)
 \le\bigl(12n^{1/2+1/q}+Cm\bigr)\mathcal E(f).
\]
Take \(m=4\lceil3n^{1/2+1/q}\rceil\). Then
\(m\ge12n^{1/2+1/q}\), which gives
\(\mathcal L(f)\le(1+C)m\mathcal E(f)\), and
\[
 m\le12n^{1/2+1/q}+4\le16n^{1/2+1/q}. \qedhere
\]
\end{proof}

\begin{remark}[Choice of the density]\label{rem:simplicity}
The squared tent has the least polynomial degree in the following
class: even probability densities supported on \([-1,1]\), given
by one polynomial on \((0,1)\), whose zero extension belongs to
\(W^{1,1}(\R)\) and has finite $I(\cdot)$. Indeed, the
polynomial must vanish at \(1\). A simple zero would make
\(\rho'^2/\rho\) comparable to \((1-t)^{-1}\) near \(1\), whose
integral diverges. Hence the zero has multiplicity at least two.
Degree two is attained uniquely by \(c(1-t)^2\), and normalization
gives \(c=3/2\).
\end{remark}

\begin{remark}
The kernel $K_n=\rho^{\otimes n}$
where $\rho(t)=\cos^2(\pi t/2)\mathbf{1}_{[-1,1]}(t)$,
gives
$M(K_n)D(K_n)\leq\sqrt{2\pi n}$.
We omit the calculation.
\end{remark}

\section{Limitations of the argument}\label{sec:limitations}

\subsection{Bounds for the moment and variation criterion}

\begin{proposition}\label{prop:kernel-lower-bound}
Every $n$-dimensional unconditional probability density $K_n$ satisfying
\eqref{eq:kernel-assumptions} obeys
\begin{equation}\label{eq:kernel-lower-bound}
 M\bigl(K_n\bigr)D\bigl(K_n\bigr)\ge (1-o(1))\sqrt{\pi n/8}.
\end{equation}
\end{proposition}

\begin{proof}
Write \(K=K_n\).
Let \(c_n=\E_\varepsilon[|\varepsilon_1+\cdots+\varepsilon_n|]\).
Let \(Z=(Z_1,\ldots,Z_n)\) have density \(K\).
Write \(\ell(z)=n^{-1}\sum_{j=1}^n z_j\),  and put \(Y=\ell(Z)\).
For every \(z\in\R^n\), convexity in each coordinate gives
\[
 \E_\varepsilon\biggl|\sum_{j=1}^n\varepsilon_jz_j\biggr|
 \le c_n\bigl\|z\bigr\|_\infty.
\]
The maximum of this convex function on
\([ -\|z\|_\infty,\|z\|_\infty]^n\) occurs at a vertex.
Unconditionality therefore gives
\begin{equation} \label{eq:Y-lb}
 \E[|Y|]=\frac1n\E_Z\E_\varepsilon
      \biggl|\sum_{j=1}^n\varepsilon_jZ_j\biggr|
 \le\frac{c_n}{n}M(K).
\end{equation}
Let \(p\) be the density of \(Y=\ell(Z)\). Let
\(\chi\in C_c^\infty(\R^n)\) be an arbitrary ``smooth cutoff'' function that satisfies \(0\le\chi\le1\),
\(\chi=1\) on \(\{\|z\|_2\le1\}\), and \(\chi=0\) on
\(\{\|z\|_2\ge2\}\). For \(R>0\) and
\(\psi\in C_c^\infty(\R)\), the function
\(\chi(z/R)\psi(\ell(z))\) is a smooth compactly supported test
function on \(\R^n\). Since \(\partial_{\mathbf1}\ell=1\), weak
integration by parts gives
\begin{align*}
 \int_{\R^n}K(z)\chi(z/R)\psi'(\ell(z))\diff z
 &=-\int_{\R^n}\partial_{\mathbf1}K(z)
       \chi(z/R)\psi(\ell(z))\diff z
 -\frac1R\int_{\R^n}K(z)\bigl(\partial_{\mathbf1}\chi\bigr)(z/R)
       \psi(\ell(z))\diff z.
\end{align*}
The last term tends to zero, because \(\int K=1\) and
\[
 \frac1R\bigl|\int_{\R^n}K(z)\bigl(\partial_{\mathbf1}\chi\bigr)(z/R)
       \psi(\ell(z))\diff z\bigr|
 \le\frac{\bigl\|\psi\bigr\|_\infty\bigl\|\partial_{\mathbf1}\chi\bigr\|_\infty}{R}
 \longrightarrow0.
\]
Since \(K,\partial_{\mathbf1}K\in L_1(\R^n)\), dominated convergence
in the remaining terms yields
\[
 \int_{\R}p(t)\psi'(t)\diff t
 =\int_{\R^n}K(z)\psi'(\ell(z))\diff z
 =-\int_{\R^n}\partial_{\mathbf1}K(z)\psi(\ell(z))\diff z.
\]
The pushforward of \(\partial_{\mathbf1}K(z)\diff z\) under \(\ell\)
has an \(L_1\) density, which this identity identifies with \(p'\).
Consequently, \(p\in W^{1,1}(\R)\) and \(\|p'\|_1\le D(K)\).

Put \(H=\|p\|_\infty\). Since \(p\ge0\) tends to zero at both ends
of the line, \(2H\le\|p'\|_1\le D(K)\). Also
\(\Pr(|Y|\le t)\le2Ht\), so
\begin{equation} \label{eq:Y-ub}
 \E[|Y|]\ge\int_0^{1/(2H)}(1-2Ht)\diff t
       =\frac1{4H}\ge\frac1{2D(K)}.
\end{equation}
Combining~\eqref{eq:Y-lb} and~\eqref{eq:Y-ub} proves
\[D(K)M(K)\geq \frac{n}{2c_n}.\]
Put \(S_n=n^{-1/2}\sum_{j=1}^n\varepsilon_j\). Since
\(\E S_n^2=1\), the random variables \(|S_n|\) are uniformly
integrable. The central limit theorem therefore gives
\[
 \frac{c_n}{\sqrt n}=\E\bigl|S_n\bigr|\longrightarrow
 \E|G|=\sqrt{\frac2\pi},\qquad G\sim N(0,1).
\]
Thus \(c_n=(1+o(1))\sqrt{2n/\pi}\), which proves the claim.
\end{proof}

\subsection{A characterization for product kernels}

\begin{proposition}\label{prop:product-characterization}
Let \(\rho\in W^{1,1}(\R)\) be a fixed even probability density,
independent of \(n\), and put \(K_n(z)=\prod_{j=1}^n\rho(z_j)\).
Then
\[
 M\bigl(K_n\bigr)D\bigl(K_n\bigr)=O(\sqrt n)
\]
if and only if \(\rho\) has bounded support and \(I(\rho)<\infty\).
\end{proposition}

\begin{proof}
Sufficiency is \autoref{lem:product-kernel}. For necessity, let
\((T_j)_{j\ge1}\) be independent with density \(\rho\), and set
\(S_j=\rho'(T_j)/\rho(T_j)\). Then
\[
 M\bigl(K_n\bigr)=\E\max_{j\le n}\bigl|T_j\bigr|,
 \qquad D\bigl(K_n\bigr)=\E\biggl|\sum_{j=1}^nS_j\biggr|.
\]
The variables \(S_j\) are symmetric, and
\(0<\E|S_j|=\|\rho'\|_1<\infty\). Conditional on their magnitudes,
the scalar Khintchine inequality gives
\begin{equation}\label{eq:score-lower-bound}
 D\bigl(K_n\bigr)\ge\frac1{\sqrt3}\E
       \biggl(\sum_{j=1}^n S_j^2\biggr)^{1/2}
 \ge\sqrt{\frac n3}\E\bigl|S_1\bigr|.
\end{equation}
Therefore the assumed bound forces \(M(K_n)\) to remain bounded.
But \(\max_{j\le n}|T_j|\) increases almost surely to the essential
supremum of \(|T_1|\), so \(\rho\) has bounded support.

Since \(M(K_n)\ge\E|T_1|>0\), the assumed bound also gives
\(D(K_n)\le B\sqrt n\) for some finite \(B\). For every \(R>0\),
\eqref{eq:score-lower-bound} implies
\[
 B\ge\frac1{\sqrt3}\E
       \biggl(\frac1n\sum_{j=1}^n\min\bigl\{S_j^2,R\bigr\}\biggr)^{1/2}.
\]
The law of large numbers and bounded convergence, followed by
monotone convergence as \(R\to\infty\), give
\(I(\rho)=\E S_1^2\le3B^2<\infty\).
\end{proof}

\subsection{Relation to the smoothing and approximation scheme}\label{sec:gmn}

We verify that the general construction fits the smoothing and approximation scheme from
\cite[Section 1.1]{GMN11}.
Fix $n\in\mathbb N$ and $m\in4\mathbb N$.
Choose probability
measures \(\nu_1,\ldots,\nu_n\) on \(\Z_m^n\), and probability laws
\(\beta_1,\beta_2\) on pairs \((x,y)\) with
\(x-y\in\{-1,0,1\}^n\), interpreted modulo \(m\). For
\(T_jf=f*\nu_j\), the scheme requires, for every Banach space \(X\)
and every \(f:\Z_m^n\to X\),
\begin{align}
 \frac1n\sum_{j=1}^n\E_x\bigl\|T_jf(x)-f(x)\bigr\|^q
 &\le A^q\int\bigl\|f(x)-f(y)\bigr\|^q\diff\beta_1(x,y),
       \label{eq:gmn-approximation}\\
 \E_{x,\varepsilon}\biggl\|
   \sum_{j=1}^n\varepsilon_j
       \bigl(T_jf\bigl(x+e_j\bigr)-T_jf\bigl(x-e_j\bigr)\bigr)\biggr\|^q
 &\le S^q\int\bigl\|f(x)-f(y)\bigr\|^q\diff\beta_2(x,y).
       \label{eq:gmn-smoothing}
\end{align}

\begin{proposition}\label{prop:gmn}
Every unconditional probability density \(K\) satisfying
\eqref{eq:kernel-assumptions} gives a scheme with
\[
 A=3+2M(K),\qquad S=2+D(K).
\]
One can take \(\beta_2\) to be the law of \((x,x+\varepsilon)\).
\end{proposition}

\begin{proof}
Let \(V\) have density \(K\), and let \(U\) be independent and uniform
on \([0,1)^n\). Let \(U^{(j)}\) agree with \(U\) except that its
\(j\)-th coordinate is zero. Define
\begin{equation}\label{eq:discrete-kernel}
 T_jf(x)=\E_{U,V}f\bigl(x+e_j+2\bigl\lfloor U^{(j)}-V\bigr\rfloor\bigr).
\end{equation}
This is convolution with the probability law of
\(-e_j-2\lfloor U^{(j)}-V\rfloor\), reduced modulo \(m\).

Write \(x=2y+\eta\). From the definition of \(F_\eta\) and
\(G_\eta=F_\eta*K\),
\[
 T_jf\bigl(x+e_j\bigr)=\E_U G_\eta\bigl(y+U^{(j)}+e_j\bigr),\qquad
 T_jf\bigl(x-e_j\bigr)=\E_U G_\eta\bigl(y+U^{(j)}\bigr).
\]
The fundamental theorem of calculus gives
\begin{equation}\label{eq:discrete-gradient}
 T_jf\bigl(x+e_j\bigr)-T_jf\bigl(x-e_j\bigr)
       =\int_{[0,1)^n}\partial_jG_\eta(y+t)\diff t.
\end{equation}
For uniform \(x=2y+\eta\) and independent uniform \(t\in[0,1)^n\),
the point \(u=y+t\) is Haar-uniform on \(\mathbb T\) and independent
of \(\eta\). Since the integral in \eqref{eq:discrete-gradient} is
over the same cube for every \(j\), Jensen's inequality and
\eqref{eq:gradient} give
\begin{multline*}
 \E_{x,\varepsilon}\biggl\|
   \sum_{j=1}^n\varepsilon_j
       \bigl(T_jf\bigl(x+e_j\bigr)-T_jf\bigl(x-e_j\bigr)\bigr)\biggr\|^q
 =\E_{\eta,y,\varepsilon}\biggl\|
     \int_{[0,1)^n}\sum_{j=1}^n\varepsilon_j
            \partial_jG_\eta(y+t)\diff t\biggr\|^q\\
 \le\E_{\eta,y,t,\varepsilon}
        \bigl\|\partial_\varepsilon G_\eta(y+t)\bigr\|^q
   =\E_{\eta,u,\varepsilon}
        \bigl\|\partial_\varepsilon G_\eta(u)\bigr\|^q
 \le\bigl(2+D(K)\bigr)^q\mathcal E\bigl(f\bigr)^q.
\end{multline*}
This proves \eqref{eq:gmn-smoothing} with \(S=2+D(K)\) and
\(\beta_2\) the law of \((x,x+\varepsilon)\).

For approximation, compare each \(T_j\) with the common averaging
operator
\begin{align*}
 Tf(x)=\E_{U,V}f\bigl(x+2\lfloor U-V\rfloor\bigr)
      =\int_{[0,1)^n}G_\eta(y+t)\diff t,
        \qquad x=2y+\eta.
\end{align*}
Since for \(t\in[0,1)^n\),
\[
F_\eta(y+t)
=f\bigl(2\lfloor y+t\rfloor+\eta\bigr)
=f(2y+\eta)
=f(x),
\]
Jensen's inequality
and \eqref{eq:approximation} give
\begin{multline*}
 \bigl(\E_x\bigl\|Tf(x)-f(x)\bigr\|^q\bigr)^{1/q}
 =\bigl(\E_{\eta,y}\bigl\|
    \int_{[0,1)^n}\bigl(G_\eta-F_\eta\bigr)(y+t)\diff t
       \bigr\|^q\bigr)^{1/q}\\
 \le\bigl(\E_{\eta,u}\bigl\|G_\eta(u)-F_\eta(u)\bigr\|^q\bigr)^{1/q}
 \le2(1+M(K))\mathcal E(f).
\end{multline*}
To compare \(T_j\) and \(T\), use the same \(U,V\) in both averages.
Since \(0\le U_j<1\), we have
\(\lfloor U_j-V_j\rfloor-\lfloor-V_j\rfloor\in\{0,1\}\), and hence
\[
 e_j+2\bigl\lfloor U^{(j)}-V\bigr\rfloor-2\lfloor U-V\rfloor
     \in\bigl\{-e_j,e_j\bigr\}.
\]
Thus their arguments differ by a single coordinate step. Jensen's
inequality and translation invariance of the uniform \(x\) imply
\begin{align*}
 \bigl(\E_x\bigl\|T_jf(x)-Tf(x)\bigr\|^q\bigr)^{1/q}
 &\le\bigl(\E_{x,U,V}\bigl\|
    f\bigl(x+e_j+2\bigl\lfloor U^{(j)}-V\bigr\rfloor\bigr)
      -f\bigl(x+2\lfloor U-V\rfloor\bigr)
       \bigr\|^q\bigr)^{1/q}\\
 &=\bigl(\E_x\bigl\|f\bigl(x+e_j\bigr)-f(x)\bigr\|^q\bigr)^{1/q},
\end{align*}
where either sign of the coordinate step has the same averaged cost.
The triangle inequality now gives
\begin{align}
 \bigl(\E_x\bigl\|T_jf(x)-f(x)\bigr\|^q\bigr)^{1/q}
 &\le\bigl(\E_x\bigl\|T_jf(x)-Tf(x)\bigr\|^q\bigr)^{1/q}
       +\bigl(\E_x\bigl\|Tf(x)-f(x)\bigr\|^q\bigr)^{1/q}\notag\\
 &\le(A-1)\mathcal E(f)
       +\bigl(\E_x\bigl\|f\bigl(x+e_j\bigr)-f(x)\bigr\|^q\bigr)^{1/q},
       \label{eq:discrete-approximation}
 \end{align}
since \(A-1=2(1+M(K))\).

Take \(\beta_1\) to be the following mixture: with probability
\((A-1)/A\), sample \((x,x+\varepsilon)\); with probability \(1/A\),
sample \((x,x+e_J)\), where \(J\) is uniform on
\(\{1,\ldots,n\}\). All these choices are independent. Apply
\(((A-1)a+b)^q\le A^{q-1}((A-1)a^q+b^q)\) to
\eqref{eq:discrete-approximation} and average over \(j\).
This is \eqref{eq:gmn-approximation}.
\end{proof}

Whenever \(m>cA\) for a sufficiently large universal constant \(c\),
\cite[Proposition 4.1]{GMN11} gives \(AS\gtrsim_q\sqrt n\).
For our choice \(m=4\lceil3n^{1/2+1/q}\rceil\) and
\(A=3+4\sqrt n\), this hypothesis holds for all sufficiently large
\(n\), for each fixed \(q\). Thus the construction attains the optimal
order in that universal scheme. The elementary continuous bound
\eqref{eq:kernel-lower-bound} expresses the corresponding limitation
of the moment and variation criterion directly.

\appendix
\section{Sharp metric cotype for K-convex spaces}\label{app:k-convex}

We give two different continuous-torus proofs of the sharp metric cotype theorem for K-convex Banach space from \cite[Theorem~4.1]{MN08}.
We retain the
notation $q,C,\mathcal L(f),\mathcal E(f),\mathbb T,F_\eta$
from \eqref{eq:cotype}, \eqref{eq:long-sign}, and
\eqref{eq:extension}. The first proof uses the definition of
K-convexity directly, with a different convolution kernel for
each coordinate. The second proof uses type--cotype duality and
one squared-tent product kernel. Pisier's theorem identifies
K-convexity with nontrivial Rademacher type, so these are two
proofs for the same class of spaces.

\subsection{Direct use of K-convexity}\label{app:direct-proof}

For \(h:\{-1,1\}^n\to X\), its Walsh--Fourier coefficient
corresponding to the singleton $\{j\}$ is
\[
 \hat h_{\{j\}}=\E_\delta\bigl[\delta_jh(\delta)\bigr],
\]
where \(\delta\) is a uniform sign vector.
Define the Rademacher projection by
\[
 \bigl(\Rad_nh\bigr)(\varepsilon)
 =\sum_{j=1}^n\varepsilon_j\hat h_{\{j\}}.
\]
 For \(s\ge2\), write
\[
 \kappa_s(X)=\sup_{n\ge1}
 \bigl\|\Rad_n\bigr\|_{L_s(\{-1,1\}^n;X)\to L_s(\{-1,1\}^n;X)}.
\]
The space \(X\) is \emph{K-convex} if \(\kappa_2(X)<\infty\).
For \(q\ge2\), the Kahane--Khintchine inequality gives
\[
 \bigl\|\Rad_nh\bigr\|_{L_q}
 \le b_q\bigl\|\Rad_nh\bigr\|_{L_2}
 \le b_q\kappa_2(X)\bigl\|h\bigr\|_{L_2}
 \le b_q\kappa_2(X)\bigl\|h\bigr\|_{L_q},
\]
where \(b_q\) depends only on \(q\). Thus $\kappa_q(X)<\infty$ for K-convex $X$, with
\begin{equation}\label{eq:app-projection-q}
 \kappa_q(X)\le b_q\kappa_2(X).
\end{equation}
See also \cite[\S~2]{MN08}.

\begin{theorem}[{\cite{MN08}}]\label{thm:k-convex-sharp}
Let \(2\le q<\infty\), and suppose that \(X\) is K-convex and
satisfies \eqref{eq:cotype} with constant \(C\). For every
\(n\in\N\), every positive integer \(m\) divisible by four, and
every \(f:\Z_m^n\to X\),
\begin{equation}\label{eq:k-convex-all-scales}
 \mathcal L(f)\le
 \bigl(4n^{1/q}+C\kappa_q(X)m\bigr)\mathcal E(f).
\end{equation}
In particular, for
\[
 m=4\bigl\lceil n^{1/q}\bigr\rceil\le8n^{1/q},
\]
one has \(\mathcal L(f)\le(1+C\kappa_q(X))m\mathcal E(f)\).
Consequently, \(X\) has sharp metric cotype \(q\).
\end{theorem}

\begin{proof}
Let \(F_\eta\) be the extension in \eqref{eq:extension}, and define
\begin{equation}\label{eq:k-convex-kernels}
 K_j(z)=\bigl(1-\bigl|z_j\bigr|\bigr)_+\prod_{k\ne j}\frac12\1_{[-1,1]}\bigl(z_k\bigr),
 \qquad G_{\eta,j}=F_\eta*K_j,
 \qquad 1\le j\le n.
\end{equation}
Each \(K_j\) is an unconditional probability density supported in
\([-1,1]^n\). Fix \(j\), and let \(V_j\) have density \(K_j\),
independently of \(\eta,u,\varepsilon\).
By convolution,
\(G_{\eta,j}(u)=\E_{V_j}F_\eta(u-V_j)\). Jensen's inequality and
unconditionality, which implies that \(\varepsilon\odot V_j\) has
the same law as \(V_j\), give
\begin{align*}
 \E_{\eta,u}\bigl\|F_\eta(u)-G_{\eta,j}(u)\bigr\|^q
 &\le\E_{V_j}\E_{\eta,u}
       \bigl\|F_\eta(u)-F_\eta\bigl(u-V_j\bigr)\bigr\|^q
 =\E_{V_j}\E_{\eta,u,\varepsilon}
       \bigl\|F_\eta(u)-F_\eta\bigl(u-\varepsilon\odot V_j\bigr)\bigr\|^q.
\end{align*}
For each fixed \(v\in[-1,1]^n\), \autoref{lem:real-increments}
gives
\[
 \bigl(\E_{\eta,u,\varepsilon}
       \bigl\|F_\eta(u)-F_\eta(u-\varepsilon\odot v)\bigr\|^q\bigr)^{1/q}
 \le2\bigl\lceil\bigl\|v\bigr\|_\infty\bigr\rceil\mathcal E(f)
 \le2\mathcal E(f),
\]
since \(-\varepsilon\) is also a uniform sign vector.
Averaging the \(q\)-th power of this bound over \(V_j\) and taking
the \(q\)-th root proves
\begin{equation}\label{eq:k-convex-approximation}
 \bigl(\E_{\eta,u}\bigl\|F_\eta(u)-G_{\eta,j}(u)\bigr\|^q\bigr)^{1/q}
 \le2\mathcal E(f).
\end{equation}

The weak derivative in coordinate \(j\) is
\begin{equation}\label{eq:k-convex-kernel-derivative}
 \partial_jK_j(z)
 =-2\operatorname{sgn}\bigl(z_j\bigr)\,2^{-n}\1_{[-1,1]^n}(z).
\end{equation}
Thus the kernels satisfy the regularity assumption of
\autoref{prop:smoothing-criterion}.

Let \(Z\) be uniform on \([-1,1]^n\), independently of
\(\eta,u,\varepsilon\), and put
\(\delta=(\operatorname{sgn}(Z_1),\ldots,\operatorname{sgn}(Z_n))\).
Then \(\delta\) is a uniform sign vector, and
\eqref{eq:k-convex-kernel-derivative} gives
\[
 \partial_jG_{\eta,j}(u)
 =-2\E_Z\bigl[\delta_j\bigl(F_\eta(u-Z)-F_\eta(u)\bigr)\bigr].
\]
For fixed \(\eta,u\),
\[
-\frac12\sum_{j=1}^n\varepsilon_j \partial_jG_{\eta,j}(u)
 =\sum_{j=1}^n \varepsilon_j \E_Z\bigl[\delta_j\bigl(F_\eta(u-Z)-F_\eta(u)\bigr)\bigr]=
\Rad_n \bigl(\E_Z \bigl[F_\eta(u-Z)-F_\eta(u)\mid\delta\bigr]\bigr).
\]
Thus, the Rademacher projection bound and Jensen's inequality give
\begin{align}
 \biggl(\E_{\eta,u,\varepsilon}
       \biggl\|\sum_{j=1}^n\varepsilon_j
                    \partial_jG_{\eta,j}(u)\biggr\|^q\biggr)^{1/q}
 &\le2\kappa_q(X)
       \bigl(\E_{\eta,u,Z}
          \bigl\|F_\eta(u-Z)-F_\eta(u)\bigr\|^q\bigr)^{1/q}
 \le4\kappa_q(X)\mathcal E(f),
       \label{eq:k-convex-gradient}
\end{align}
where the last step is \autoref{lem:real-increments}, averaged over
\((|Z_1|,\ldots,|Z_n|)\).

By \eqref{eq:k-convex-approximation} and
\eqref{eq:k-convex-gradient}, \autoref{prop:smoothing-criterion}
applies with \(A=2\) and \(S=4\kappa_q(X)\), proving
\eqref{eq:k-convex-all-scales}. Taking
\(m=4\lceil n^{1/q}\rceil\) gives the asserted sharp scaling.
\end{proof}

\subsection{Using Rademacher type and cotype duality}\label{app:duality}

For the second proof, put $q'=q/(q-1)$, so that $1<q'\le2$
and $1/q+1/q'=1$. We write $X^*$ for the space of bounded
real-linear functionals $x^*:X\to\R$, with its operator norm, and
$\langle x^*,x\rangle=x^*(x)\in\R$.

A Banach space $Y$ has \emph{Rademacher type $p$}, where
$1\le p\le2$, if there is a finite constant $T$ such that
\begin{equation}\label{eq:app-type-definition}
 \biggl(\E_\varepsilon
       \biggl\|\sum_{j=1}^N\varepsilon_jy_j\biggr\|^p\biggr)^{1/p}
 \le T\biggl(\sum_{j=1}^N\bigl\|y_j\bigr\|^p\biggr)^{1/p}
\end{equation}
for every finite family $(y_j)$ in $Y$. The least such constant
is denoted by $T_p(Y)$. Type is \emph{nontrivial} if
$T_p(Y)<\infty$ for some $p>1$.
The Rademacher projection and the constants $\kappa_s(X)$ were
introduced in \autoref{app:direct-proof}. Pisier's theorem states
that $X$ has nontrivial Rademacher type if and only if it is
K-convex \cite{Pisier82K}; see also \cite[\S~2]{MN08} and
\cite{HNVW17}. Together with \eqref{eq:app-projection-q}, this
gives $\kappa_q(X)<\infty$ whenever $X$ has nontrivial type.

The next lemma records the classical duality implication from
cotype $q$ of a K-convex space to type $q'$ of its dual;
see Pisier \cite{Pisier82Dual} and \cite{HNVW17} for the
type--cotype duality theory. We include the finite-cube proof to
keep track of the constants and the exponent.

\begin{lemma}\label{lem:app-dual-type}
If $X$ satisfies \eqref{eq:cotype} with constant $C$ and
$\kappa_q(X)<\infty$, then $X^*$
has type $q'=q/(q-1)$, with
\begin{equation}\label{eq:app-dual-type}
 T_{q'}\bigl(X^*\bigr)\le C\kappa_q(X).
\end{equation}
\end{lemma}
\begin{proof}
For $h:\{-1,1\}^N\to X$, cotype and the definition
of $\kappa_q(X)$ give
\begin{equation}\label{eq:app-walsh-coefficients}
 \biggl(\sum_{j=1}^N\bigl\|\hat h_{\{j\}}\bigr\|^q\biggr)^{1/q}
 \le C\bigl\|\Rad_Nh\bigr\|_{L_q(X)}
 \le C\kappa_q(X)\bigl\|h\bigr\|_{L_q(X)}.
\end{equation}
Now fix $x_1^*,\ldots,x_N^*\in X^*$. By the definition of
$\hat h_{\{j\}}$, followed by H\"older's inequality for the finite sum and
\eqref{eq:app-walsh-coefficients},
\begin{multline*}
 \biggl|\E_\delta
   \biggl\langle\sum_{j=1}^N\delta_jx_j^*,h(\delta)\biggr\rangle\biggr|
 =\biggl|\sum_{j=1}^N\bigl\langle x_j^*,\hat h_{\{j\}}\bigr\rangle\biggr|\\
 \le\biggl(\sum_{j=1}^N\bigl\|x_j^*\bigr\|^{q'}\biggr)^{1/q'}
       \biggl(\sum_{j=1}^N\bigl\|\hat h_{\{j\}}\bigr\|^q\biggr)^{1/q}
 \le C\kappa_q(X)
       \biggl(\sum_{j=1}^N\bigl\|x_j^*\bigr\|^{q'}\biggr)^{1/q'}
       \bigl\|h\bigr\|_{L_q(X)}.
\end{multline*}
To compute the supremum over $\|h\|_{L_q(X)}\le1$, put
\[
 g(\delta)=\sum_{j=1}^N\delta_jx_j^*,
 \qquad L=\bigl(\E_\delta\|g(\delta)\|^{q'}\bigr)^{1/q'}.
\]
H\"older's inequality gives
\[
 \bigl|\E_\delta\langle g(\delta),h(\delta)\rangle\bigr|
 \le\bigl(\E_\delta\|g(\delta)\|^{q'}\bigr)^{1/q'}
       \bigl(\E_\delta\|h(\delta)\|^q\bigr)^{1/q}
 \le L
 \qquad\bigl(\|h\|_{L_q(X)}\le1\bigr).
\]
Assume without loss of generality that $L>0$. For $0<\theta<1$, the
definition of the dual norm allows us to choose, for each of the
finitely many $\delta$, a vector $u_\delta\in X$, changing its
sign if necessary, such that
\[
 \|u_\delta\|\le1,
 \qquad
 \langle g(\delta),u_\delta\rangle
 \ge(1-\theta)\|g(\delta)\|.
\]
Take $u_\delta=0$ when $g(\delta)=0$, and define
\[
 h_\theta(\delta)
 =\frac{\|g(\delta)\|^{q'-1}}{L^{q'-1}}u_\delta.
\]
Since $(q'-1)q=q'$, this choice satisfies
\[
 \|h_\theta\|_{L_q(X)}^q
 \le\frac{\E_\delta\|g(\delta)\|^{(q'-1)q}}{L^{(q'-1)q}}
 =\frac{\E_\delta\|g(\delta)\|^{q'}}{L^{q'}}=1,
\]
and
\begin{equation*}
 \E_\delta\langle g(\delta),h_\theta(\delta)\rangle
 =\frac{\E_\delta\bigl[\|g(\delta)\|^{q'-1}
            \langle g(\delta),u_\delta\rangle\bigr]}{L^{q'-1}}
 \ge(1-\theta)\frac{\E_\delta\|g(\delta)\|^{q'}}{L^{q'-1}}
 =(1-\theta)L.
\end{equation*}
Letting $\theta\downarrow0$ proves the identity
\[
 \sup_{\|h\|_{L_q(X)}\le1}
   \biggl|\E_\delta
     \biggl\langle\sum_{j=1}^N\delta_jx_j^*,h(\delta)
       \biggr\rangle\biggr|
 =L
 =\biggl(\E_\delta
       \biggl\|\sum_{j=1}^N\delta_jx_j^*\biggr\|^{q'}\biggr)^{1/q'}.
\]
Taking this supremum in the preceding coefficient bound gives
the type inequality
\eqref{eq:app-type-definition} for $X^*$, with the constant in
\eqref{eq:app-dual-type}.
\end{proof}


\begin{lemma}\label{lem:app-type-coefficients}
Suppose that $T_{q'}(X^*)\le T$. Let $\xi_1,\ldots,\xi_N$ be
independent symmetric real random variables in $L_{q'}$ on a
probability space, and let $Y$ be a finite-valued $X$-valued
random variable on that same probability space. Then, for every $a\in X$,
\begin{equation}\label{eq:app-type-coefficients}
 \biggl(\sum_{j=1}^N\bigl\|\E\bigl[\xi_jY\bigr]\bigr\|^q\biggr)^{1/q}
 \le T\max_j\bigl\|\xi_j\bigr\|_{L_{q'}}
       \bigl(\E\bigl\|Y-a\bigr\|^q\bigr)^{1/q}.
\end{equation}
No independence between $Y$ and the family $(\xi_j)$ is required.
\end{lemma}
\begin{proof}
Symmetry means that $\xi_j$ and $-\xi_j$ have the same law.
Together with independence, this implies that inserting an
independent sign in every coordinate preserves the joint law of
$(\xi_1,\ldots,\xi_N)$. Hence, for $x_j^*\in X^*$,
\begin{equation*}
 \E\biggl\|\sum_{j=1}^N\xi_jx_j^*\biggr\|^{q'}
 =\E_\xi\E_\varepsilon
       \biggl\|\sum_{j=1}^N\varepsilon_j\xi_jx_j^*\biggr\|^{q'}
 \le T^{q'}\sum_{j=1}^N\E\bigl[|\xi_j|^{q'}\bigr]\|x_j^*\|^{q'}
 \le T^{q'}\max_j\bigl\|\xi_j\bigr\|_{L_{q'}}^{q'}
       \sum_{j=1}^N\bigl\|x_j^*\bigr\|^{q'}.
\end{equation*}
Since $q'>1$, symmetry and integrability imply $\E\xi_j=0$.
We may therefore replace $Y$ by $Y-a$ in every coefficient.
Scalar H\"older's inequality and the preceding bound give
\begin{multline*}
 \biggl|\sum_{j=1}^N
       \bigl\langle x_j^*,\E\bigl[\xi_jY\bigr]\bigr\rangle\biggr|
 =\biggl|\E\biggl\langle
       \sum_{j=1}^N\xi_jx_j^*,Y-a\biggr\rangle\biggr|\\
 \le\bigl(\E\bigl\|Y-a\bigr\|^q\bigr)^{1/q}
       \biggl(\E\biggl\|\sum_{j=1}^N\xi_jx_j^*\biggr\|^{q'}\biggr)^{1/q'}
 \le T\max_j\bigl\|\xi_j\bigr\|_{L_{q'}}
       \bigl(\E\bigl\|Y-a\bigr\|^q\bigr)^{1/q}
       \biggl(\sum_{j=1}^N\bigl\|x_j^*\bigr\|^{q'}\biggr)^{1/q'}.
\end{multline*}
To justify the duality step explicitly, put
\[
 v_j=\E\bigl[\xi_jY\bigr],\qquad
 B=\biggl(\sum_{j=1}^N\|v_j\|^q\biggr)^{1/q}.
\]
These expectations exist because $Y$ has finite range and the
$\xi_j$ are integrable. For any $x_1^*,\ldots,x_N^*\in X^*$
with $\sum_j\|x_j^*\|^{q'}\le1$, H\"older's inequality gives
\[
 \biggl|\sum_{j=1}^N\langle x_j^*,v_j\rangle\biggr|
 \le\biggl(\sum_{j=1}^N\|x_j^*\|^{q'}\biggr)^{1/q'}
       \biggl(\sum_{j=1}^N\|v_j\|^q\biggr)^{1/q}
 \le B.
\]
We now exhibit functionals for which equality holds. If $B=0$,
all the $v_j$ are zero and the assertion is immediate. If $B>0$,
the real Hahn--Banach theorem gives $\phi_j\in X^*$ such that
\[
 \|\phi_j\|\le1,\qquad
 \langle\phi_j,v_j\rangle=\|v_j\|;
\]
take $\phi_j=0$ when $v_j=0$. Define
\[
 x_j^*=\frac{\|v_j\|^{q-1}}{B^{q-1}}\phi_j.
\]
Since $(q-1)q'=q$, these functionals satisfy
\[
 \sum_{j=1}^N\|x_j^*\|^{q'}
 \le\frac{\displaystyle\sum_{j=1}^N\|v_j\|^{(q-1)q'}}
          {B^{(q-1)q'}}
 =\frac{\displaystyle\sum_{j=1}^N\|v_j\|^q}{B^q}=1,
\]
whereas
\[
 \sum_{j=1}^N\langle x_j^*,v_j\rangle
 =\frac{\displaystyle\sum_{j=1}^N
              \|v_j\|^{q-1}\langle\phi_j,v_j\rangle}{B^{q-1}}
 =\frac{\displaystyle\sum_{j=1}^N\|v_j\|^q}{B^{q-1}}=B.
\]
Consequently,
\[
 \sup_{\sum_{j=1}^N\|x_j^*\|^{q'}\le1}
     \biggl|\sum_{j=1}^N\langle x_j^*,v_j\rangle\biggr|
 =\biggl(\sum_{j=1}^N\|v_j\|^q\biggr)^{1/q}.
\]
Taking this supremum in the preceding estimate proves
\eqref{eq:app-type-coefficients}.
\end{proof}


\begin{theorem}\label{thm:app-dual-type-sharp}
Let $X$ be a Banach space such that $X^*$ has Rademacher
type $q'=q/(q-1)$, and put $T=T_{q'}(X^*)$. For every $n\in\N$,
every $m\in4\N$, and every $f:\Z_m^n\to X$,
\begin{equation}\label{eq:app-type-sharp}
 \mathcal L(f)\le
 \bigl(4n^{1/q}+\sqrt3\,Tm\bigr)\mathcal E(f).
\end{equation}
Consequently $m=4\lceil n^{1/q}\rceil\le8n^{1/q}$ is
admissible for sharp metric cotype $q$, with
$\Gamma=1+\sqrt3\,T$.
\end{theorem}
\begin{proof}
Use the extension $F_\eta$ from \eqref{eq:extension} and the
normalized torus averages. Set
\begin{equation}\label{eq:app-type-kernel}
 \rho(t)=\tfrac32\bigl(1-|t|\bigr)_+^2,\qquad
 K(z)=\prod_{j=1}^n\rho\bigl(z_j\bigr),\qquad
 G_\eta(u)=\bigl(F_\eta*K\bigr)(u)=\E_ZF_\eta(u-Z),
\end{equation}
where $Z$ has density $K$ and is independent of $\eta,u$.
Since $\rho$ is even and supported on $[-1,1]$, the law of
$Z$ is unconditional and supported on $[-1,1]^n$.
Inserting an independent uniform sign vector into $Z$ and
applying \eqref{eq:real-increments} for each fixed $Z=z$ gives
\begin{align}
 \E_{\eta,u,Z}\bigl\|F_\eta(u-Z)-F_\eta(u)\bigr\|^q
 &=\E_Z\E_{\eta,u,\varepsilon}
       \bigl\|F_\eta(u-\varepsilon\odot Z)-F_\eta(u)\bigr\|^q
 \le 2^q\mathcal E\bigl(f\bigr)^q.
 \label{eq:app-type-joint-increment}
\end{align}
Here $\lceil\|z\|_\infty\rceil\le1$ on the support of $K$,
and $-\varepsilon$ has the same law as $\varepsilon$.
Jensen's inequality for the expectation over $Z$ now gives
\begin{equation}\label{eq:app-type-approximation}
 \bigl\|F-G\bigr\|_{L_q(\eta,u)}\le2\mathcal E(f).
\end{equation}

We next justify differentiation of $G_\eta$.
The density $\rho$ is absolutely continuous on $\R$, with
\[
 \rho'(t)=-3\operatorname{sgn}(t)(1-|t|)
 \quad(0<|t|<1),
\]
and derivative zero outside $[-1,1]$, almost everywhere.
Consequently
$\partial_jK(z)=\rho'(z_j)\prod_{k\ne j}\rho(z_k)$ belongs
to $L_1(\R^n)$. The fundamental theorem of calculus and
continuity of translations in $L_1$ show that the coordinate
difference quotients of $K$ converge to $\partial_jK$ in
$L_1$. Since $F_\eta$ is bounded, convolution turns this
convergence into uniform convergence. Moreover,
$F_\eta*\partial_jK$ is continuous, because its change under a
translation is bounded by $\|F_\eta\|_\infty$ times the
$L_1$ change of the translated $\partial_jK$. Thus
$G_\eta$ is continuously differentiable and
\[
 \partial_jG_\eta(u)
 =\int_{\R^n}F_\eta(u-z)\partial_jK(z)\diff z.
\]
These vector integrals lie in the finite-dimensional span of the
range of $f$.

Define the score variables by
\[
 s_j(Z)=\frac{\rho'\bigl(Z_j\bigr)}{\rho\bigl(Z_j\bigr)}
 =-\frac{2\operatorname{sgn}\bigl(Z_j\bigr)}{1-\bigl|Z_j\bigr|}
 \quad\bigl(0<\bigl|Z_j\bigr|<1\bigr),
\]
setting their values to zero on the remaining null sets.
They are independent, since the coordinates of $Z$ are
independent, and symmetric, since $\rho$ is even and the
displayed score is odd. Direct integration gives
\[
 \E s_j=0,\qquad
 \E\bigl|s_j\bigr|^2
 =\int_{-1}^1\frac{\rho'\bigl(t\bigr)^2}{\rho(t)}\diff t
 =\int_{-1}^1 6\diff t=12.
\]
In particular, $q'\le2$ implies
$\|s_j\|_{L_{q'}}\le\sqrt{12}$.
The derivative formula and $\E s_j=0$ imply
\begin{equation}\label{eq:app-type-score}
 \partial_jG_\eta(u)
 =\E_Z\bigl[s_j(Z)F_\eta(u-Z)\bigr]
 =\E_Z\bigl[s_j(Z)
       \bigl(F_\eta(u-Z)-F_\eta(u)\bigr)\bigr].
\end{equation}
For fixed $\eta,u$, apply
\autoref{lem:app-type-coefficients} on the probability space
of $Z$, with $\xi_j=s_j(Z)$, $Y=F_\eta(u-Z)$, and
$a=F_\eta(u)$. It follows that
\[
 \biggl(\sum_{j=1}^n\bigl\|\partial_jG_\eta(u)\bigr\|^q\biggr)^{1/q}
 \le\sqrt{12}\,T
       \bigl(\E_Z\bigl\|F_\eta(u-Z)-F_\eta(u)\bigr\|^q\bigr)^{1/q}.
\]
Raise this inequality to the $q$th power, average over
$\eta,u$, and use \eqref{eq:app-type-joint-increment} to get
\begin{equation}\label{eq:app-type-gradient}
 \biggl(\sum_{j=1}^n\E_{\eta,u}
       \bigl\|\partial_jG_\eta(u)\bigr\|^q\biggr)^{1/q}
 \le2\sqrt{12}\,T\mathcal E(f).
\end{equation}
To finish, use only the endpoint integration steps in the proof of
\autoref{prop:smoothing-criterion}, without applying cotype again.
Specifically, \eqref{eq:replace-F-w-G} with $G_{\eta,j}=G_\eta$
and the first two steps of \eqref{eq:G-bound} give
\begin{equation*}
 \mathcal L(f)
 \le 2n^{1/q}\bigl(\E_{\eta,u}
       \bigl\|F_\eta(u)-G_\eta(u)\bigr\|^q\bigr)^{1/q}
 +\frac m4
       \biggl(\sum_{j=1}^n\E_{\eta,u}
       \bigl\|\partial_jG_\eta(u)\bigr\|^q\biggr)^{1/q}
 \le\bigl(4n^{1/q}+\sqrt3\,Tm\bigr)\mathcal E(f),
\end{equation*}
where the last step uses \eqref{eq:app-type-approximation} and
\eqref{eq:app-type-gradient}. This proves \eqref{eq:app-type-sharp}.
Finally, for
$m=4\lceil n^{1/q}\rceil$, the term $4n^{1/q}$ is at most
$m$, and $\lceil n^{1/q}\rceil\le2n^{1/q}$.
\end{proof}

\begin{corollary}[Mendel--Naor]\label{cor:app-type-cotype}
Let $X$ be a Banach space with nontrivial Rademacher type
satisfying \eqref{eq:cotype} with constant $C$. Then $X$ has
sharp metric cotype $q$.
More precisely, for every $n\in\N$, $m\in4\N$, and
$f:\Z_m^n\to X$,
\begin{equation}\label{eq:app-type-cotype-sharp}
 \mathcal L(f)\le
 \bigl(4n^{1/q}+\sqrt3\,C\kappa_q(X)m\bigr)\mathcal E(f).
\end{equation}
One may take $m=4\lceil n^{1/q}\rceil\le8n^{1/q}$ and
$\Gamma=1+\sqrt3\,C\kappa_q(X)$.
\end{corollary}
\begin{proof}
Pisier's theorem and \eqref{eq:app-projection-q} imply
$\kappa_q(X)<\infty$. By \autoref{lem:app-dual-type},
$T_{q'}(X^*)\le C\kappa_q(X)$. Substitute this bound in
\autoref{thm:app-dual-type-sharp}.
\end{proof}

\begingroup
\printbibliography

@article{ANN18,
  author = {Andoni, Alexandr and Naor, Assaf and Neiman, Ofer},
  title = {Snowflake universality of {W}asserstein spaces},
  journal = {Ann. Sci. \'{E}c. Norm. Sup\'{e}r. (4)},
  fjournal = {Annales Scientifiques de l\'{E}cole Normale Sup\'{e}rieure.
              Quatri\`eme S\'{e}rie},
  volume = {51},
  number = {3},
  year = {2018},
  pages = {657--700},
  issn = {0012-9593, 1873-2151},
  mrclass = {28A33 (30L05 51F99 53C23)},
  mrnumber = {3831034},
  doi = {10.24033/asens.2363}
}

@unpublished{CSZ26,
  author = {Cheng, Q. and Sun, L. and Zhang, Y.},
  title = {The optimal scaling parameter in metric cotype for
           {Alexandrov} spaces of nonnegative curvature},
  year = {2026},
  note = {Preprint},
  eprint = {2609.08754},
  eprinttype = {arxiv},
  eprintclass = {math.FA}
}

@unpublished{CWX26,
  author = {Cheng, Qingjin and Wang, Yue and Xiang, Bo},
  title = {Sharp metric cotype inequalities for {$L_1$} via nonlinear cut smoothing},
  year = {2026},
  note = {Preprint},
  eprint = {2609.08749},
  eprinttype = {arxiv},
  eprintclass = {math.FA}
}

@article{EMN19,
  author = {Eskenazis, Alexandros and Mendel, Manor and Naor, Assaf},
  title = {Nonpositive curvature is not coarsely universal},
  journal = {Invent. Math.},
  fjournal = {Inventiones Mathematicae},
  volume = {217},
  number = {3},
  year = {2019},
  pages = {833--886},
  issn = {0020-9910, 1432-1297},
  mrclass = {53C23 (46B03 51F99 53C21)},
  mrnumber = {3989255},
  doi = {10.1007/s00222-019-00878-1}
}

@article{GMN11,
  author = {Giladi, Ohad and Mendel, Manor and Naor, Assaf},
  title = {Improved bounds in the metric cotype inequality for {Banach} spaces},
  journal = {J. Funct. Anal.},
  fjournal = {Journal of Functional Analysis},
  volume = {260},
  year = {2011},
  number = {1},
  pages = {164--194},
  issn = {0022-1236, 1096-0783},
  mrclass = {46B07 (46B09 46B20)},
  mrnumber = {2733575},
  mrreviewer = {Mark C. Veraar},
  doi = {10.1016/j.jfa.2010.08.015},
  url = {https://doi.org/10.1016/j.jfa.2010.08.015},
  eprint = {1003.0279},
  eprinttype = {arxiv},
  eprintclass = {math.FA}
}

@book{HNVW17,
  author = {Hyt{\"o}nen, Tuomas and van Neerven, Jan and Veraar, Mark and Weis, Lutz},
  title = {Analysis in {Banach} Spaces. {Volume II}: Probabilistic Methods and Operator Theory},
  series = {Ergebnisse der Mathematik und ihrer Grenzgebiete. 3. Folge},
  volume = {67},
  publisher = {Springer},
  location = {Cham},
  year = {2017}
}

@unpublished{JLW26,
  author = {Jiao, Yong and Luo, Sijie and Wu, Lian},
  title = {The sharp scale inequality for the {Schatten} trace class},
  year = {2026},
  note = {Preprint},
  eprint = {2610.21445},
  eprinttype = {arxiv},
  eprintclass = {math.FA}
}

@article{MN08,
  author = {Mendel, Manor and Naor, Assaf},
  title = {Metric cotype},
  journal = {Ann. of Math. (2)},
  fjournal = {Annals of Mathematics. Second Series},
  volume = {168},
  year = {2008},
  number = {1},
  pages = {247--298},
  issn = {0003-486X, 1939-8980},
  mrclass = {46B07 (05C12 46B20 54E35 90C27)},
  mrnumber = {2415403},
  mrreviewer = {Mikhail Ostrovskii},
  doi = {10.4007/annals.2008.168.247},
  url = {https://doi.org/10.4007/annals.2008.168.247}
}

@incollection{Pisier82Dual,
  author = {Pisier, Gilles},
  title = {On the duality between type and cotype},
  booktitle = {Martingale Theory in Harmonic Analysis and Banach Spaces},
  series = {Lecture Notes in Mathematics},
  volume = {939},
  publisher = {Springer},
  location = {Berlin},
  year = {1982},
  pages = {131--144},
  doi = {10.1007/BFb0096265}
}

@article{Pisier82K,
  author = {Pisier, Gilles},
  title = {Holomorphic semi-groups and the geometry of {Banach} spaces},
  journal = {Ann. of Math. (2)},
  volume = {115},
  number = {2},
  pages = {375--392},
  year = {1982},
  doi = {10.2307/1971396}
}

@article{VW10,
  author = {Veomett, E. and Wildrick, K.},
  title = {Spaces of small metric cotype},
  journal = {J. Topol. Anal.},
  fjournal = {Journal of Topology and Analysis},
  volume = {2},
  number = {4},
  year = {2010},
  pages = {581--597},
  issn = {1793-5253, 1793-7167},
  mrclass = {30L05 (46B85)},
  mrnumber = {2748218},
  mrreviewer = {Florent Baudier},
  doi = {10.1142/S1793525310000422},
  eprint = {1001.3326},
  eprinttype = {arxiv},
  eprintclass = {math.MG}
}
\endgroup
\end{document}